\documentclass[11pt,a4paper]{article}
\usepackage[inner=26mm,outer=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor,fancyhdr,tikz}
\usepackage{hyperref}
\definecolor{ink}{RGB}{20,57,79}
\definecolor{link}{RGB}{12,82,104}
\definecolor{warm}{RGB}{162,67,25}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={Counting common zeros of spherical harmonics},
pdfauthor={},pdfsubject={Real spherical harmonics, winding numbers and local degrees}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sph}{S^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}

\newcommand{\wind}{\operatorname{wind}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}}{}#1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\usepackage{array}
\newcommand{\HH}{\mathcal H}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} Counting common zeros of spherical harmonics\par}
\end{center}
\begin{abstract}
Two real spherical harmonics of degree \(n\) on \(S^2\) can have just
two common zeros. What weight should a singular zero carry if the
lower bound \(2n\) for transverse intersections is to survive?
We prove that the greatest common divisor of the two vanishing orders
suffices, which implies Gichev's conjecture with product weights.
This weight is the sharp local bound for the absolute index.
For harmonic germs on a surface we determine the indices compatible
with two prescribed leading forms. We then find the minimum number of
transverse intersections for arbitrary pairs of degrees on \(S^2\)
and for equal degrees in every higher dimension. Finally, two
independent harmonics of the same degree can share a curve that
no finite union of circles covers if and only if the degree is
at least five.
We specify which statements have been verified in Lean~4.
\end{abstract}

\sect{What should a common zero count for?}\label{intro}
On the unit sphere, consider the two functions
\[
           u=\Re(X+\ii Y)^n,\qquad v=\Im(X+\ii Y)^n .
\]
They vanish together only at the poles. At each pole, however, each
function has \(n\) smooth nodal branches. This example of Gichev
\cite{G} separates two questions. How few distinct common zeros can
there be? How much intersection can concentrate at one point?

Write \(\mathcal H_n\) for the restrictions to the unit sphere of real
homogeneous harmonic polynomials of degree \(n\) in three variables.
For \(u,v\in\mathcal H_n\), put \(Z=\{p\in\sph:u(p)=v(p)=0\}\).
At a zero of a nonzero harmonic, count each smooth two-sided nodal
branch once. The count equals the order of vanishing
(Lemma~\ref{lem:leading}). Denote these orders by \(k_p\) and \(\ell_p\).
Gichev raised the counting problem in 2004 \cite[pp.~3--4 of the preprint]{G04}.
He later conjectured, with support from computer experiments, that the
bound \(2n\) holds when each pair of branches at a common zero is counted
\cite[pp.~9--10 of the preprint]{G}. He proved the bound \(2n\)
when one harmonic is zonal. We obtain the following estimate.
\begin{theorem}\label{main}
If \(n\ge1\) and \(Z\) is finite, then
\begin{equation}\label{eq:main}
                 \sum_{p\in Z}\gcd(k_p,\ell_p)\ \ge\ 2n .
\end{equation}
Equality occurs in every degree.
\end{theorem}

\begin{cor}\label{distinct}
If the two orders are relatively prime at each common zero, then
\(\# Z\ge 2n\). This includes simultaneous singularities of coprime
orders and requires no transversality.
\end{cor}

For finite \(Z\), writing \(g_p=\gcd(k_p,\ell_p)\), we obtain
\[
  2n\le\sum_{p\in Z}g_p\le\sum_{p\in Z}\min(k_p,\ell_p)
                  \le\sum_{p\in Z}k_p\ell_p .
\]
The rightmost bound answers Gichev's question. An infinite common set
already gives an infinite count. The two poles above give equality in
\eqref{eq:main}. For orders \(3,5\) the three weights are \(1,3,15\).
Theorem~\ref{localsharp} explains why the smallest weight has a
geometric meaning.

\paragraph{The local and global steps.}
A small circle about a common zero maps under \((u,v)\) to a loop
about the origin. Its winding number is the local index. In
Section~\ref{sec:local} an angular shear performs a Euclidean
reduction on the two frequencies while preserving the index.
It works even when the initial terms vanish on a common ray.
For planar harmonic germs we also determine the full range of
indices when both initial forms are fixed (Theorem~\ref{spec}).
These same indices occur on the sphere when one component is
a single angular mode (Corollary~\ref{modeclass}).

Both the product bound and the bound with \(\min(k_p,\ell_p)\)
follow from known results. Positivity on a space of low-degree
polynomials gives the global count, as in cubature
\cite[Theorem~3.2]{HOS}. Khovanskii \cite[Section~4]{Kh} counts
signs at simple points by a signature. The local signature formula
of Eisenbud and Levine \cite{EL} and the elementary bound for the local degree
\(|d_p|\le\min(k_p,\ell_p)\) then suffice.
Proposition~\ref{minimum} gives a short alternative using Jordan
chains. The sharper gcd weight requires the arithmetic restriction
on local indices in Theorem~\ref{wind}. We give two
proofs of the signed estimate (Proposition~\ref{signed}).
Their Lean versions share the construction of simple fibres and the
local winding argument.

\paragraph{When the count changes.}
Akhiezer and Kazarnovskii \cite[Section~5, Remark~2]{AK} ask for a lower
bound on the number of common points. Section~\ref{sec:minima}
distinguishes the transverse minimum from the unrestricted minimum.
On \(S^2\) the transverse minimum grows with the degree only for a
pair of equal degrees. For any finite list of degrees the pairwise
minima can even be attained simultaneously. For \(s\) harmonics of
one positive degree on \(S^s\), \(s\ge3\), parity alone decides the
minimum. Section~\ref{sec:curves} treats the case left out of the
finite count. Starting in degree five an infinite intersection need
not consist of circles and finitely many points.

\sect{How much index can one point carry?}\label{sec:local}
Orient a circle by increasing angle. The index of an isolated common zero
is the winding number of \(u+\ii v\) along a sufficiently small positive
circle about it. Its absolute value is independent of the orientation
chosen in the domain.

\subsection{Branches and the angular reduction}
\begin{lemma}\label{lem:leading}
In geodesic polar coordinates \((s,t)\) about a zero of a nonzero
\(u\in\mathcal H_n\), one has \(u(s,t)=s^k F(s,t)\), where \(1\le k\le n\),
\(F\) is real analytic across \(s=0\), and
\[
            F(0,t)=A\cos(kt-\alpha),\qquad A\ne0 .
\]
There are exactly \(k\) distinct unoriented tangent lines to regular
smooth nodal arcs through the zero. Each line supports one analytic branch.
\end{lemma}
\begin{proof}
Rotate the zero to the north pole. In the chart \((x,y,1)\) the defining
form restricts to a nonzero polynomial of degree at most \(n\). Its order
at the origin is unchanged on passing to normal coordinates, since the
coordinate change is nonsingular and the homogeneous scaling factor is a
unit. The first nonzero homogeneous Taylor term in normal coordinates is
harmonic for the Euclidean Laplacian. Indeed, the terms of degree \(k-2\)
in \(\Delta_{\sph}u+n(n+1)u=0\) give its Laplacian, with the linear case
automatic. A planar homogeneous harmonic of degree \(k\) restricts to the
indicated sinusoid. Analyticity gives the claimed factorization.

The \(2k\) angular zeros at \(s=0\) are simple. The implicit function
theorem gives a unique angular graph near each, and compactness excludes
any remaining zeros for small \(s\). The identity
\(u(-s,t)=u(s,t+\pi)\) pairs opposite graphs into regular analytic arcs.
Every regular nodal arc has a tangent annihilated by the leading term,
so this accounts for all tangent lines.
\end{proof}

\begin{theorem}[Local bound]\label{wind}
Let \(F,G\colon\R^2\to\R\) be \(C^1\). Suppose their values at
\(t=0\) and \(t=2\pi\) agree for each sufficiently small positive \(s\),
and that for every real \(t\)
\[
 F(0,t)=A\cos(kt-\alpha),\qquad
 G(0,t)=B\cos(\ell t-\beta),
 \qquad AB\ne0,\quad k,\ell\in\Z_{>0}.
\]
For all sufficiently small \(s>0\) for which the loop avoids zero,
\[
                 |\wind(F(s,\cdot)+\ii G(s,\cdot))|
                     \le \gcd(k,\ell).
\]
\end{theorem}
\begin{proof}
For sufficiently small \(s\), \(F(s,\cdot)\) has at most \(2k+1\)
zeros on the closed interval. This follows by the same simple-root
and compactness argument, allowing a zero at both endpoints. A loop of
winding \(d\) must meet the imaginary axis at least \(2|d|\) times on
the half-open interval. A continuous argument changes by \(2\pi d\)
and crosses that many distinct levels \(\pi/2+j\pi\), with one endpoint
excluded. Hence \(|d|\le k\).

Interchanging the two components changes only the sign of the winding.
Assume \(k\le\ell\). If \(k\mid\ell\), the estimate just proved suffices.
Otherwise put \(x=kt-\alpha\), \(y=\ell t-\beta\) and replace \(G\) by
\begin{equation}\label{shear}
             H=G-2(B/A)\cos(y-x)F .
\end{equation}
Multiplying the subtracted term by a parameter in \([0,1]\) gives a
homotopy through loops avoiding zero. At each angle the transformation
is an invertible shear. In particular it acts on the actual loop at
positive \(s\), even near shared limiting directions (Figure~\ref{fig:shear}). At \(s=0\),
\[
 H(0,t)=B\bigl(\cos y-2\cos(y-x)\cos x\bigr)=-B\cos(y-2x).
\]
The new frequency \(m=|\ell-2k|\) satisfies
\(0<m<\ell\) and \(\gcd(k,m)=\gcd(k,\ell)\). Induction on the sum
of the frequencies proves the assertion.
\end{proof}

\begin{cor}\label{pointwise}
At each isolated common zero with orders \(k,\ell\), the absolute
local degree is at most \(\gcd(k,\ell)\).
\end{cor}
\begin{proof}
Apply Lemma~\ref{lem:leading} to both components. Dividing them by
\(s^k\) and \(s^\ell\) preserves the winding by positive diagonal
rescaling. The divided profiles extend analytically across \(s=0\)
and are defined for all real \(s,t\). Apply Theorem~\ref{wind}.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.07cm,y=1.07cm]
\foreach \x/\a in {0/0,4.6/0.5,9.2/1}{
  \begin{scope}[shift={(\x,0)}]
  \draw[thin,gray!55] (-1.35,0)--(1.35,0) (0,-1.85)--(0,1.85);
  \draw[color=link,line width=0.69pt] plot[domain=0:360,samples=481,variable=\t]
      ({sin(3*\t)},{sin(5*\t)+0.23*cos(9*\t)-2*\a*cos(2*\t)*sin(3*\t)});
  \fill[warm] (0,0) circle[radius=1.75pt];
  \node[font=\small] at (0,-2.14) {\(\tau=\a\)};
  \end{scope}
}
\end{tikzpicture}
\caption{A shear from frequencies \(3,5\) to \(3,1\).
The coordinates are \(\sin 3t\) and
\(\sin 5t+0.23\cos 9t-2\tau\cos 2t\sin 3t\). The origin is marked.
The perturbation separates the common leading directions. At every
zero of \(\sin 3t\) the second coordinate stays fixed.}
\label{fig:shear}
\end{figure}

\paragraph{A common principal part.}
The same bound holds at an isolated common zero of two smooth real
germs of finite positive orders whose leading terms are harmonic for
the same positive definite quadratic differential operator.
After a linear change of coordinates, Taylor's formula with integral
remainder gives smooth polar profiles after division by the respective
powers of the radius. A cutoff in the radius gives the setting of
Theorem~\ref{wind}. In particular this applies to two Laplace--Beltrami
eigenfunctions of finite orders on the same smooth surface, even for
different eigenvalues. In degree \(k-2\) of the equation only the
principal part frozen at the point acts on the term of order \(k\).
The same reasoning applies to two smooth scalar second-order linear
homogeneous elliptic equations with proportional principal matrices
at the point.

\subsection{Sharpness for spherical harmonics}\label{sec:sharp}
The two initial sinusoids may have common zeros. In that case the
next terms determine which side of the origin the loop takes.
We now choose those terms inside one spherical eigenspace.
\begin{theorem}\label{localsharp}
For every \(k,\ell\ge1\) there is a positive integer \(N\) and a pair
of real spherical harmonics of degree \(N\) having an isolated common
zero of orders \(k,\ell\) and local degree \(-\gcd(k,\ell)\) in oriented
coordinates at the north pole.
\end{theorem}

\begin{lemma}\label{sharpcurve}
Let \(d=\gcd(k,\ell)\) and let \(M\) be a positive odd multiple of \(k\).
For every sufficiently small \(\eps>0\), the loop
\[
       \sin kt+\ii\bigl(\sin\ell t+\eps\cos Mt\bigr),
                   \qquad 0\le t\le 2\pi,
\]
avoids zero and has winding number \(-d\).
\end{lemma}
\begin{proof}
Put \(a=k/d\), \(b=\ell/d\), \(x=dt\), and \(q=M/k\).
Define the continuous sine quotients and the complex function
\[
       D_j(x)=\frac{\sin(jx)}{\sin x},\qquad
       Q(x)=D_a(x)+\ii D_b(x),
\]
filling in the removable values
\(D_j(h\pi)=j(-1)^{(j-1)h}\) for \(h\in\Z\).
The coprimality of \(a,b\) implies \(Q(x)\ne0\) for all \(x\).
Indeed, simultaneous zeros of the numerators force \(x\in\pi\Z\).
The loop \(Q(dt)\) has winding zero since \(Q(2\pi d-x)=Q(x)\)
and the two halves retrace each other.

Consider the homotopy, with \(0\le u\le1\),
\[
 H_u(x)=Q(x)\sin x+\ii\eps\bigl((1-u)Q(x)\cos x+u\cos(qax)\bigr).
\]
Its first endpoint is \(Q(x)(\sin x+\ii\eps\cos x)\) and its last
endpoint is the loop in the lemma. To check nonvanishing, compute
\begin{align*}
 \frac{\cos x}{\eps}\Im\bigl(\overline{Q(x)}H_u(x)\bigr)
   &=(1-u)|Q(x)|^2\cos^2x\\
   &\quad + uD_a(x)\cos x\cos(qax).
\end{align*}
At \(x=h\pi\) the last product \(D_a(x)\cos x\cos(qax)\) equals \(a\)
because \(q\) is odd. The right side is strictly positive in a
neighborhood of these points uniformly in \(u\). On the remaining
compact set, \(Q(x)\sin x\) is bounded away from zero and the perturbation
is uniformly small. This proves nonvanishing throughout.
The ellipse \(\sin x+\ii\eps\cos x\) is traversed clockwise \(d\) times,
giving winding \(-d\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{localsharp}]
Take \(N=(2\ell+1)k>\max(k,\ell)\). For \(1\le j\le N\) put
\[
  R_j(s)=\frac{P_N^{(j)}(\cos s)}{P_N^{(j)}(1)},\qquad
  A_j(s)=(\sin s)^j R_j(s),
\]
where \(P_N\) is the Legendre polynomial with \(P_N(1)=1\) and
the superscript means ordinary differentiation. The denominator
is \((N+j)!/(2^j j!(N-j)!)\) by Rodrigues' formula. In particular
\(R_j(0)=1\) and \(R_N\equiv1\).
The functions \(A_j(s)\sin jt\) and \(A_j(s)\cos jt\) are the usual
real degree-\(N\) modes. For completeness, differentiating Legendre's
equation \(j\) times gives for \(J=P_N^{(j)}\)
\[
 (1-z^2)J''-2(j+1)zJ'+(N-j)(N+j+1)J=0 .
\]
Substitution of \(z=\cos s\) gives the radial eigenvalue equation
\(A_j''+\cot(s)A_j'+(N(N+1)-j^2/\sin^2s)A_j=0\).
The modes extend smoothly over the poles since
\((\sin s)^j e^{\ii jt}=(X+\ii Y)^j\) on the sphere.

Use the pair
\begin{equation}\label{modes}
   u=A_k(s)\sin kt,\qquad
   v=A_\ell(s)\sin\ell t+A_N(s)\cos Nt .
\end{equation}
The orders are \(k,\ell\). For all small positive \(s\) divide by
\(A_k(s),A_\ell(s)\), respectively. Both factors are positive and
\[
   \eps(s)=(\sin s)^{N-\ell} R_N(s)/R_\ell(s)\ \longrightarrow\ 0^+ .
\]
Lemma~\ref{sharpcurve} gives a nonvanishing loop of winding \(-\gcd(k,\ell)\)
for every such \(s\), proving isolation as well as the degree claim.
\end{proof}

\paragraph{The rest of the sphere.}
The explicit pair \eqref{modes} also has finite common zero set.
Away from the poles the first zero set is a finite union of meridians
and latitude circles. On each such latitude the nonzero frequency-\(N\)
term in \(v\) prevents identical vanishing. Along a meridian \(kt\in\pi\Z\)
one has \(\cos Nt=\pm1\). If \(\sin\ell t\ne0\), the lower order
term dominates near the pole. Otherwise only the upper term remains.
In both cases the restriction is a nonzero trigonometric polynomial
in \(s\) and has finitely many zeros.

The example proves optimality of the pointwise upper bound on the
absolute local degree as a function of the two orders alone. A global
count can also use information about other zeros, their signs and the
common degree.

\subsection{The complete index range for harmonic germs}\label{sec:germs}
The angular bound only used the leading terms and regularity of the
profiles. To see the effect of imposing harmonicity on the full
germs, we now work with the equation \(\Delta u=\Delta v=0\).
The harmonic equation constrains every Taylor coefficient, whereas
the argument of Corollary~\ref{pointwise} needs just the leading
forms. The classification below therefore requires a separate
argument to transfer it to spherical eigenfunctions.
Lyzzaik \cite{Lyz} studies light harmonic maps, El~Amrani et
al.\ \cite{E} analyze smooth critical points and Luce and S\`ete
\cite{LS} treat anti-analytic degree one. Here we fix both real
leading forms.

On an oriented Riemannian surface let \(u,v\) be real harmonic functions
for the same metric. Assume an isolated common zero \(o\), with finite
positive orders \(k,\ell\). The local degree is the winding number of
\(u+\ii v\) around a positively oriented small circle. Write
\(g=\gcd(k,\ell)\).

\begin{theorem}\label{spec}
Fix both nonzero leading forms in an oriented isothermal coordinate.
If they share a zero ray, the possible local degrees are exactly
\[
           \{0\}\ \cup\ \{\pm d:\ d>0,\ d\mid g\}.
\]
Each degree is attained by harmonic polynomials in the coordinate.
If the leading forms have no common zero ray, they already determine the degree. Its absolute value is either \(0\) or \(g\).
\end{theorem}

\paragraph{Straightening the first coordinate.}
Isothermal coordinates reduce harmonicity to the plane Laplace
equation. Choose a common ray as the positive real axis. Write the
initial terms as \(A\Im z^k\) and \(B\Im z^\ell\) for nonzero real
\(A,B\). After dividing the first component by \(A\), take a
holomorphic germ with this imaginary part and zero constant term.
It equals \(z^k U(z)\) with \(U(0)=1\). The analytic branch of
\(U^{1/k}\) equal to one at zero gives the biholomorphic coordinate
\(zU^{1/k}\), tangent to the identity. The leading forms are preserved.
The sign of \(A\) only changes the sign convention for the degree.
In the resulting coordinate the two functions have the form
\[
 u=r^k\sin(kt),\qquad v=\sum_{i\ge\ell}r^i M_i(t),
 \quad M_i(t)=a_i\cos(it)+b_i\sin(it),\quad M_\ell=B\sin(\ell t).
\]
Here and below we use the normalization \(A=1\).

\paragraph{The last ray to separate.}
On each of the \(2k\) zero rays of \(u\) there is a first nonzero
sample \(M_i(t)\) by convergence and isolation. Its sign equals the
sign of \(v(r,t)\) for all sufficiently small \(r>0\), uniformly on
these finitely many rays. Choose a ray maximizing this first order
\(q\). Then \(q>\ell\) since there is a shared leading ray. Rotate
this ray to zero, changing the sign of the first component if needed.
All \(M_i\) with \(i<q\) are now pure sine terms \(c_i\sin(it)\).
Set
\[
 d=\gcd\big(\{k\}\cup\{i<q:c_i\ne0\}\big).
\]
In particular \(d\mid g\). Among the zero rays of \(u\) precisely
\(\sin(dt)=0\) survive all terms of order \(<q\), by B\'ezout's
identity. Elsewhere on those rays the first nonzero term is an odd
function of \(t\), so opposite angles \(t,-t\) give opposite signs.
On the surviving rays the signs are those of
\(M_q(t)=b\cos(qt-\phi)\) with \(b>0\), with no zero samples.

\paragraph{Counting crossings.}
For a continuous nonvanishing loop with coordinates \(\sin(kt),V(t)\)
the degree is
\begin{equation}\label{cross}
 -\frac12\sum_{j=0}^{2k-1}(-1)^j\sgn V(j\pi/k).
\end{equation}
Indeed, positive imaginary-axis crossings contribute the negative of
the sign of the horizontal velocity. The sum of the horizontal
velocity signs over all crossings is zero. This also follows by
approximating \(V\) by a smooth periodic function preserving the
finitely many signs. The positive radial multiplier of \(u\) may
be removed without affecting the degree.

The nonsurviving rays cancel in pairs in \eqref{cross}. On the
surviving grid \(t=j\pi/d\), the sign multiplied by the crossing
weight is the sign of \(\cos((q+k)t-\phi)\). There are
\(a=2d/\gcd(q+k,2d)\) distinct phases on a regular polygon, each
repeated \(2d/a\) times. For even \(a\) the signed count is zero.
For odd \(a\), every open semicircle avoiding the vertices at its
ends contains either \((a+1)/2\) or \((a-1)/2\) vertices. Thus the
absolute degree is \(d/a\), a divisor of \(d\).

\paragraph{Reflection and reduction of the winding.}
Here is the route used in Lean. Set \(S=\sin(dt)\),
\(A=\sin(kt)/S\) with removable values filled in,
\(V(t)=v(r,t)\) at a sufficiently small fixed radius,
\(B=S(t)(V(t)-V(-t))\), and \(H=\cos((q+k+d)t-\phi)\).
The real functions \(A,B\) are even, periodic, and never vanish
simultaneously. Indeed \(A\) is nonzero at \(S=0\), while at any
zero of \(A\) the two samples of \(V\) have opposite signs.
Thus \(A+\ii B\) has winding zero by retracing.

At \(AS=0\) the values \(V\) and \(BS+AH\) have the same strict
sign. At \(A=0\) this follows from reflection. At \(S=0\) use
\[
 A=(k/d)\cos(kt)\cos(dt),\qquad
 \cos(kt)\cos(dt)H=\cos(qt-\phi).
\]
Interpolate the second coordinate from \(V\) to \(BS+AH\). Next
interpolate the first from \(AS\) to \(AS-BH\). At \(BS+AH=0\),
\[
             AS(AS-BH)=(AS)^2+(BS)^2>0,
\]
because \(AS=0\) would contradict strict sign agreement in the
first step. The final loop equals \((A+\ii B)(S+\ii H)\). Its winding
is that of the second factor. This is a multiple of
\(h=\gcd(d,q+k+d)\) by periodicity and has absolute value at most
\(h\) by Theorem~\ref{wind} applied to a constant family. Thus it is \(0\)
or \(\pm h\), as required.

\paragraph{Realizing each divisor.}
Fix \(d>0\) dividing \(g\). Keep \(u=\Im z^k\), and use
\[
 v=B\Im z^\ell+\Im z^p+\Re(e^{-\ii\phi}z^q),\qquad
 p=d+2k(\ell+1),\quad q=j+k+d+2k(p+1).
\]
The exponents satisfy \(\ell<p<q\). At \(\sin(kt)=0\) one has
\(\sin(pt)=\sin(dt)\). The surviving rays after the two sine
terms are exactly \(\sin(dt)=0\). There the last cosine has the
same samples as \(\cos((j+k+d)t-\phi)\), hence the reflection
argument gives the winding of
\(\sin(dt)+\ii\cos(jt-\phi)\).
For \(j=d,\phi=0\) this is \(-d\). For \(j=d,\phi=\pi\) it is
\(d\). For \(j=0,\phi=0\) it is zero. In each case the final cosine
is nonzero on the surviving rays, so the common zero is isolated.
Multiplying the first component by its original factor and rotating
back restores the prescribed initial forms.

\paragraph{A smaller example.}
Take \(k=12,\ell=18\). Then \(g=6\), yielding
\[
                 -6,\ -3,\ -2,\ -1,\ 0,\ 1,\ 2,\ 3,\ 6.
\]
For example, \(u=\Im z^{12}\) and
\(v=\Im z^{18}+\Im z^{21}+\Re z^{24}\) give degree \(-3\).
The surviving grid has spacing \(\pi/3\), and the six weighted cosine
samples are all positive. A degree of \(4\) is impossible here.

\paragraph{If only the initial forms are harmonic.}
With the same common-ray hypothesis, every integer between \(-g\)
and \(g\) occurs for real polynomial germs with these initial forms.
Take \(u=\Im z^k\) in the normalization above and start with
\(v=B\Im z^\ell\). The nonshared samples in \eqref{cross}
cancel by reflection. On the \(2g\) shared rays we can prescribe
the signs independently. For a chosen pair of opposite rays, take
the product of linear forms cutting out all the other shared lines.
Multiplication by one further linear form nonzero on the chosen pair
reverses the parity of the product. Thus up to an overall sign we
can give the same or opposite signs at the two samples. Multiply by
a power of \(x^2+y^2\) to put the term above degree \(\ell\).
Add one such term per pair. This leaves the other prescribed samples
unchanged and makes the zero isolated. The \(2g\) contributions in
\eqref{cross} now range independently over \(\pm1/2\).
In particular \(4\) occurs for \(k=12,\ell=18\) under this weaker
condition.

\paragraph{No common ray.}
The leading loop is uniformly separated from zero after positive
rescaling of each component, so higher terms leave the degree unchanged.
For \(u=\Im z^k\) and leading second term \(b r^\ell\cos(\ell t-\phi)\),
\(b>0\), put \(a=k/g,\ c=\ell/g\). The degree vanishes when \(a+c\)
is odd, by pairing crossings at distance \(\pi/g\).
When \(a,c\) are both odd, the distinct weighted phases form an
\(a\)-gon repeated \(2g\) times. Therefore the degree is
\(-g(-1)^{(a-1)/2}\sgn(\cos(a\phi))\). Indeed the sum of the signs on
the \(a\)-gon is \(+1\) or \(-1\), and its product is the sign of
\(2^{1-a}\cos(a\phi)\) by the factorization of \(X^a-1\).
This completes Theorem~\ref{spec}.

\paragraph{Why the principal part matters.}
For arbitrary real analytic germs take \(u=\Re z^3\) and
\(v=|z|^2\Im z^3\). Positive radial scaling gives index \(3\) for
orders \(3,5\). Even two distinct elliptic metrics can give this
failure. Take \(u=\Re(x+\ii y)^3\) and \(v=\Im(x+\ii\sqrt3\,y)^5\).
Their operators are \(\partial_x^2+\partial_y^2\) and
\(\partial_x^2+\tfrac13\partial_y^2\). At the three zeros of
\(\cos 3t\) in \([0,\pi)\), the arguments of \(x+\ii\sqrt3\,y\)
are \(\pi/4,\pi/2,3\pi/4\). The signs of \(v\) are \(-,+,-\),
equal to those of the derivative of \(\cos 3t\). Both signs reverse
at antipodes. The signed crossing count gives index \(-3\).

\subsection{Which of these indices occur on the sphere?}
There is a direct link between the two local problems. In
Theorem~\ref{localsharp} the first function has a single angular
frequency about the pole. For this class we can give an exact
answer, even requiring a finite common zero set on the whole sphere.

\begin{cor}\label{modeclass}
Fix nonzero planar harmonic leading forms of orders \(k,\ell\)
at the north pole. Require \(u,v\in\HH_N\), with \(u\) a single
angular mode about this pole, and \(Z\) finite. For every sufficiently
large \(N\) the possible indices at the pole are exactly those in
Theorem~\ref{spec}.
\end{cor}
\begin{proof}
Rotate the angular origin so that the first form is \(A\Im z^k\).
Write \(A_j(s)\) for the radial factors used in \eqref{modes},
now in degree \(N\). Then \(u=A A_k(s)\sin(kt)\) and
\[
             v=\sum_{j=\ell}^{N} A_j(s)M_j(t)
\]
for real sinusoids \(M_j\) of frequency \(j\), allowing zero
coefficients. Indeed the constant angular mode is absent since
\(v\) vanishes at the pole. Together with the zonal mode the sine
and cosine modes above are linearly independent by their frequencies
and number \(2N+1=\dim\HH_N\). Here the dimension also follows
by expanding a harmonic form in powers of the third coordinate,
since the first two binary coefficients are free and the Laplace
equation determines the rest.

On every ray \(t=h\pi/k\) some \(M_j(t)\ne0\) by isolation.
Since \(A_j(s)/s^j\to1\), replacing each \(A_j(s)\) by \(s^j\)
does not change the first nonzero sign on any of these finitely
many rays for sufficiently small \(s>0\). Linear interpolation
of the radial factors then preserves the winding, because the
first component can vanish only on these rays. The replacement
gives a pair of planar harmonic polynomials with the prescribed
initial forms. This proves the restriction.

Conversely, the realizations in Theorem~\ref{spec} have first
component \(A\Im z^k\). For disjoint rays take just the leading
forms. For \(N\) above the degree of the chosen polynomials replace
\(s^j\) by \(A_j(s)\) and add \(A_N(s)\cos(Nt)\) to the second
component. The same ray test gives the required index and isolation.
On each nonpolar nodal latitude of \(u\) the new highest frequency
has nonzero coefficient. On each nodal meridian the restriction
of \(v\) is nonzero near the pole. Thus the finite-intersection
argument following \eqref{modes} applies. A single threshold for
\(N\) suffices since the list of indices is finite.
\end{proof}
The construction realizes every listed index for spherical
eigenfunctions. The exclusion of additional indices here uses the
single-frequency condition on \(u\).

\sect{From one index to the whole sphere}\label{sec:global}
The ordinary signed sum of the indices on the sphere vanishes.
To keep information about the zeros we pass to one representative
of each antipodal pair and weight the signs by moments.
First we record precisely what the moments give without any local
degree calculation.

\subsection{The positive subspace}
Let \(f,g\) be the homogeneous forms defining \(u,v\). Assume \(Z\)
finite. Neither form can vanish identically. Indeed, a nonzero
harmonic of positive degree has mean zero and takes both signs.
Removing finitely many points from \(\sph\) leaves it connected.

\begin{lemma}\label{chart}
There are orthonormal coordinates in which
\(F=f(x,y,1)\) and \(G=g(x,y,1)\) have degree \(n\) and coprime
top forms over \(\C\). In these coordinates the real algebra
\(A=\R[x,y]/(F,G)\) has dimension \(n^2\). Every element is represented
in degree at most \(2n-2\). There is a linear functional \(L\) on \(A\)
such that \(B(a,b)=L(ab)\) is positive definite on a subspace of
dimension \(n(n+1)/2\).
\end{lemma}

\begin{proof}
A common complex factor of positive degree would give a real homogeneous
common divisor \(h\) of positive degree. Indeed, take an irreducible
factor together with its conjugate, or scale it to be real if they
are associates. Then \(h\) has at most finitely many zeros on the
sphere and has a constant strict sign off them. Writing \(f=ha\)
gives a contradiction to harmonic orthogonality,
\[
           0=\int_{\sph} f a\dd\sigma
            =\int_{\sph} h a^2\dd\sigma\ne0 .
\]
Here \(\sigma\) is probability area measure and a degree-\(n\) harmonic
is orthogonal to restrictions of polynomials of degree below \(n\).
This follows by decomposing polynomials into spherical harmonics.

The projective intersection over \(\C\) is therefore finite. Choose a
real unit normal for the line at infinity so that the line misses this
intersection. Each point rules out only a proper real linear subspace
of normals. The resulting binary forms \(F_n,G_n\) have no common
projective zero, so both are nonzero and they are coprime.

For the total-degree filtration, the associated graded algebra is
\(\R[x,y]/(F_n,G_n)\). To see this, write \(P=aF+bG\). If its top
degree cancels, the highest parts of \(a,b\) are a common polynomial
multiple of \(G_n,-F_n\). Subtracting that multiple of \((G,-F)\)
from \((a,b)\) lowers the maximum degree. Iteration gives multipliers
of degree at most \(\deg P-n\) for any nonzero relation \(P\).
The two top forms are a regular sequence, so the Hilbert series is
\[
             \frac{(1-t^n)^2}{(1-t)^2}=(1+t+\cdots+t^{n-1})^2 .
\]
This gives the dimension, the degree bound, and injectivity in degrees
less than \(n\).

Put \(m=2n-2\). For any representative of degree at most \(m\), set
\begin{equation}\label{moment}
       L([P])=\int_{\sph} W^m P(X/W,Y/W)\dd\sigma(X,Y,W).
\end{equation}
The integrand is the degree-\(m\) homogenization. For a relation in
this degree range the multipliers have degree at most \(n-2\), so
homogenization followed by orthogonality gives zero. For \(n=1\)
there are no nonzero relations in the range. Thus \(L\) is well defined.
On classes represented in degree at most \(n-1\), \(L([P]^2)\) is the
integral of the square of the degree-\((n-1)\) homogenization of \(P\).
It is positive for every nonzero such \(P\).
\end{proof}

\paragraph{Relation to cubature.}
On the affine chart, \eqref{moment} integrates against
\((2\pi)^{-1}(1+x^2+y^2)^{-n-1/2}\dd x\dd y\) through degree \(2n-2\).
Counting positive directions on the space of squares is familiar from
cubature with linear operators, for instance
\cite[Theorem~3.2]{HOS}. Multiple zeros require local functionals,
which can involve derivatives. The signature computation identifies the
local contributions. The arithmetic restriction on each contribution
comes from the angular reduction in Theorem~\ref{wind}.

\subsection{A short route to Gichev's bound}
\begin{prop}\label{minimum}
For a finite common zero set on \(\sph\) in equal degree \(n\ge1\),
\[
      2n\le\sum_{p\in Z}\min(k_p,\ell_p).
\]
In particular the bound with product weights follows without an
estimate for the local index.
\end{prop}
\begin{proof}
Write \(i_+\) for positive inertia. The Artinian algebra \(A\)
is an orthogonal product of its local factors for \(B(a,b)=L(ab)\).
In a factor of real dimension \(D\) with residue field \(\C\),
multiplication by a square root of \(-1\) sends \(B\) to \(-B\).
Such a root lifts from the residue field by Newton iteration, since
the error squares at each step and the maximal ideal is nilpotent.
Hence \(2i_+\le D\), even if the form has a radical.

In a real factor at \(p\) of dimension \(D\), take a generic linear
coordinate \(t\) vanishing at \(p\). Multiplication by \(t\) is
nilpotent and self-adjoint for \(B\). The number of Jordan chains is
\[
 b=\dim_\R A_p/tA_p=\min(k_p,\ell_p).
\]
Indeed the line \(t=0\) avoids the two finite sets of tangent directions.
On restricting to it the orders are unchanged, and in the local ring
of that line the two generators generate the smaller power of a
uniformizer. The orders agree with the spherical ones, since the
chart changes each function by a unit.

Take the last \(\lfloor r/2\rfloor\) vectors in each chain
\(a,ta,\ldots,t^{r-1}a\) of length \(r\). They span a totally
isotropic subspace. For lengths \(r,s\), the sum of the two exponents
is at least \(\lceil r/2\rceil+\lceil s/2\rceil\ge\min(r,s)\),
so the powers can all be moved to the shorter chain. This subspace
has dimension at least \((D-b)/2\) and meets any positive definite
subspace trivially. Thus \(2i_+\le D+b\). Summing gives
\[
 n(n+1)\le 2i_+(B)\le n^2+\sum_{p\ {\rm real\ affine}}\min(k_p,\ell_p).
\]
Each real point lifts to two points of the sphere.
\end{proof}

\subsection{The additional information in the signs}
The Jordan argument treats a zero of orders \(3,5\) as costing up to
three positive directions in excess of negative and null directions.
The local index can account for at most one. To make this saving
globally we must choose the signs coherently.

Let \(P_{\R}\) be the set of real affine common zeros. For
\(p\in P_{\R}\) let \(d_p\) be the local degree of \((F,G)\) in the
ordered coordinates \(x,y\). Write
\[
      \binom F G=C_p(x,y)\binom{x-p_1}{y-p_2},\qquad
      E_p=[\det C_p]\in A,\qquad \omega_p=L(E_p),
\]
using entries of degree at most \(n-1\). The adjugate identity shows
that \(E_p\) is killed by \(x-p_1\) and \(y-p_2\). It is therefore
supported in the real local factor at \(p\).

Here and below we can take the rows of \(C_p\) to be divided
differences, first in \(x\) and then in \(y\). Any two choices of one
row differ by a polynomial multiple of
\((-(y-p_2),x-p_1)\), so \(E_p\) is independent of the choices.

\begin{lemma}\label{ind}
The classes \(E_p\) are linearly independent. There is a functional
\(U\) arbitrarily close to \(L\) that preserves positivity on the test
space of Lemma~\ref{chart} and satisfies
\[
 \sgn U(E_p)=\epsilon_p,\qquad
 \epsilon_p=
 \begin{cases}
  \sgn\omega_p & \omega_p\ne0,\\
  1 & \omega_p=0,\ d_p<0,\\
  -1 & \omega_p=0,\ d_p\ge0 .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Put \(s=x-p_1,\ t=y-p_2\), and write the two rows as \((a,b),(c,d)\).
If \(ad-bc=AF+BG\), multiply by \(s,t\) in turn. Since \(F,G\) are
coprime, comparing the coefficients of \(F\) modulo \(G\) gives
\(d-sA=CG\) and \(-c-tA=DG\) for polynomials \(C,D\).
Substitution would give \(G=sc+td=(tC-sD)G\), impossible at \(p\)
after cancellation. Thus \(E_p\ne0\). Multiplication by a generic
linear polynomial has the \(E_p\) as eigenvectors with distinct
eigenvalues, by the adjugate identity. Prescribe a linear functional
on these vectors with values \(\epsilon_p\) at zero moments and zero
elsewhere. Add a sufficiently small positive multiple of it to \(L\).
Positive definiteness on a fixed subspace is open.
\end{proof}

\begin{prop}[Signed count]\label{signed}
In the chart of Lemma~\ref{chart},
\begin{equation}\label{eq:signed}
  n\ \le\ \sum_{p\in P_{\R}} |d_p|
      -2\sum_{\substack{p\in P_{\R}\\ \omega_p d_p\le0}} |d_p|
  =\sum_{p\in P_{\R}}\epsilon_p d_p .
\end{equation}
In particular the penalty applies also at zero moments.
\end{prop}

We give two proofs of the signed count. The first computes a signature on the original
intersection, including its nilpotents. The second counts positive
directions only after the intersection has split into simple points.

\subsection{First proof via a signature at the original intersection}
\begin{lemma}[Signature formula for the plane section]\label{formula}
For a real linear functional \(V\) on \(A\), let \(B_V(a,b)=V(ab)\).
Suppose \(B_V\) is nonsingular and \(V(E_p)\ne0\) at every real zero.
Then
\begin{equation}\label{sigformula}
  \operatorname{sign} B_V
     =\sum_{p\in P_{\R}}\sgn V(E_p)\,d_p .
\end{equation}
\end{lemma}

This is the form of the Eisenbud--Levine--Khimshiashvili formula
needed here. To obtain it from the classical theorem, split \(A\)
as a product of local rings. These factors are mutually orthogonal.
In a real factor \(A_p\), the class \(E_p\) generates the socle and
\([\det D(F,G)]_p=(\dim_\R A_p)E_p|_{A_p}\)
\cite[Remark~3 and Lemma~4]{KW}. The smooth local quotient agrees with
the polynomial local algebra, since a power of the maximal ideal is
zero and Taylor expansion reduces every germ to a finite jet.
Applying the signature formula of \cite{EL} to \(V\) or \(-V\) gives the indicated
term. In a factor with residue field \(\C\), a square root of \(-1\)
lifts through the nilpotent maximal ideal by successive corrections
since the derivative at the root is invertible. Multiplication by the
lift takes the form to its negative, giving signature zero. We give
a direct proof of \eqref{sigformula} below as well, so no general
local signature theorem is needed for the formal verification.

\begin{lemma}\label{frobenius}
The functional in Lemma~\ref{ind} can be chosen with \(B_U\)
nonsingular.
\end{lemma}
\begin{proof}
The graded algebra \(H=\R[x,y]/(F_n,G_n)\) has one-dimensional
top piece \(H_m\). Its socle is concentrated there. Here is a direct
verification. Suppose a homogeneous \(P\) of degree \(j<m\) satisfies
\(xP=aF_n+bG_n,\ yP=cF_n+dG_n\), with homogeneous multipliers of
degree \(j+1-n\) (zero for negative degree). The relation obtained by
cross multiplication has coefficients of degree \(j+2-n<n\).
Coprimality forces both coefficients to vanish. Hence \(ya=xc\),
\(yb=xd\), and division by \(x\) in the first equation gives
\(P\in(F_n,G_n)\).

Choose a functional \(D\) on \(A\) killing degrees below \(m\) and
nonzero on the last graded piece. Any nonzero leading class in \(H\)
can be multiplied up to a nonzero class of degree \(m\), one variable
at a time. Lifting that multiplier to \(A\) proves \(B_D\) nonsingular.
Consequently \(\det(B_U+sB_D)\) is a nonzero polynomial in \(s\).
Avoid its finitely many roots while retaining all strict inequalities.
\end{proof}

\begin{proof}[First proof of Proposition~\ref{signed}]
Take \(U\) as in Lemma~\ref{frobenius}. Since the positive index of
\(B_U\) is at least \(n(n+1)/2\), Lemma~\ref{formula} gives
\[
       n=n(n+1)-n^2\le 2i_+(B_U)-\dim_\R A
        =\operatorname{sign} B_U=\sum_p\epsilon_p d_p .
\]
\end{proof}

\subsection{Splitting the intersection}
Here are the facts about nearby intersections used both to prove
Lemma~\ref{formula} directly and to give the second proof of
Proposition~\ref{signed}. Set
\[
 F_t=F+t(x^n-1),\qquad G_t=G+t(y^n-1),\qquad
 A_t=\R[x,y]/(F_t,G_t).
\]
The perturbations need not be harmonic. Coprimality at infinity
persists for small \(t\), by compactness of the complex projective line.
Arbitrarily close to zero we can take \(t\) real with all \(n^2\)
intersection points simple over \(\C\). Indeed, in the projective pencil
of the two homogenized equations the parameters admitting a singular
intersection form a closed algebraic subset of the parameter line.
Impose the two equations and the vanishing of the two-row Jacobian
minors, then project from the product with the projective plane.
This subset misses the parameter at infinity, where the intersection
is the simple grid \(x^n=y^n=1\). Hence the exceptional set is finite.

The degree reduction in Lemma~\ref{chart} applies to each \(A_t\).
Choose representatives of a basis of \(A_0=A\) of degree at most \(m\).
They remain a basis for small \(t\). Indeed, complete them to a basis
of the polynomials of degree at most \(m\) by multiples of \(F,G\) of
the allowed degrees. The corresponding determinant stays nonzero and
the dimension of \(A_t\) is constant. The same argument through degree
\(2m\) gives continuous coordinates for products. Transport any fixed
functional \(V\) by keeping its values on the chosen basis constant,
and call the result \(V_t\).

Choose disjoint small closed discs about the real zeros with zero-free
boundaries. All real roots for sufficiently small \(t\) lie inside
these discs, by projective compactness and the absence of real zeros
at infinity. For a simple fibre write \(q\to p\) if the real root \(q\)
lies in the disc about \(p\), and put \(J_q=\det D(F_t,G_t)(q)\).
Homotopy on the boundary and additivity of degree give
\begin{equation}\label{clusters}
                  \sum_{q\to p}\sgn J_q=d_p .
\end{equation}
This equality fixes the signed count in each disc, even when the
number of real roots changes.

Suppose \(V(E_p)\ne0\) for all \(p\). Define \(E_{t,q}\) by the same
divided differences as before. Its value at \(q\) is \(J_q\), and its
values at every other complex root are zero by the adjugate identity.
Since the rows depend continuously on \(t,q\), the sign of
\(V_t(E_{t,q})\) is that of \(V(E_p)\) for \(q\to p\) and sufficiently
small \(t\). If the simple fibre has \(r\) real points and \(c\)
conjugate pairs, evaluation identifies \(A_t\) with
\(\R^r\times\C^c\), where \(r+2c=n^2\). The coefficient of the
square at a real point is \(b_q=V_t(E_{t,q})/J_q\). Consequently
\begin{equation}\label{realcoef}
        \sum_{q\ {\rm real}}\sgn b_q
          =\sum_p\sgn V(E_p)\,d_p .
\end{equation}
On a complex factor the quadratic form is \(z\mapsto\lambda(z^2)\)
for a real linear functional \(\lambda\). Replacing \(z\) by \(\ii z\)
negates the form, so it has at most one positive direction.
It follows that any positive subspace of dimension \(a\) satisfies
\begin{equation}\label{inert}
          a\le c+\#\{q:b_q>0\},
          \qquad 2a-n^2\le\sum_{q\ {\rm real}}\sgn b_q .
\end{equation}

\begin{proof}[Direct proof of Lemma~\ref{formula}]
A maximal positive subspace for \(B_V\) stays positive on all
sufficiently close fibres by continuity on its unit sphere.
Apply \eqref{inert} and \eqref{realcoef} with \(a=i_+(B_V)\).
Repeat with \(-V\) and \(a=i_-(B_V)\). Since the two indices sum
to \(n^2\), the second inequality reverses the first. This gives
\eqref{sigformula}.
\end{proof}

\subsection{Second proof by counting signs on simple fibres}
\begin{proof}[Second proof of Proposition~\ref{signed}]
Take \(V=U\) from Lemma~\ref{ind}, with no condition on the radical of
the pairing on \(A\). Let \(T\) be the polynomials of degree at most
\(n-1\). For \(P\in T\), the square \(P^2\) has degree at most \(m\).
Its reduced coordinates in \(A_t\) therefore vary continuously already
in the first basis calculation above. The quadratic forms
\(P\mapsto U_t([P^2])\) on this fixed space are positive definite
at zero and hence for small \(t\), by compactness of the unit sphere
of \(T\). In particular evaluation of \(T\) in a nearby simple fibre
is injective. Substituting \(a=\dim T=n(n+1)/2\) in \eqref{inert}
and using \eqref{realcoef} yields
\[
         n\le\sum_{q\ {\rm real}}\sgn b_q
             =\sum_p\epsilon_p d_p .
\]
This proof only reduces the test squares and the determinants of
the rows. It avoids constructing a nonsingular pairing on \(A\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Each real projective zero has two antipodal lifts with the same orders.
The chart is locally nonsingular and the homogeneous rescaling is
nonzero, so the absolute local degree is \(|d_p|\) at either lift.
Discarding the penalty in \eqref{eq:signed} and applying
Corollary~\ref{pointwise} gives
\[
  2n\ \le\ 2\sum_{p\in P_{\R}}|d_p|
       \ \le\ \sum_{z\in Z}\gcd(k_z,\ell_z).
\]
The two-pole example in Section~1 proves sharpness.
\end{proof}

\begin{cor}\label{equality}
If the sum in \eqref{eq:main} is \(2n\), then at every real affine
zero one has \(|d_p|=\gcd(k_p,\ell_p)\) and \(\omega_p d_p>0\).
In particular no one of the corresponding moments can vanish.
\end{cor}
\begin{proof}
Equality forces both inequalities in the proof of Theorem~\ref{main}
to be equalities. Each local deficit is nonnegative, so it vanishes
separately. As the gcd is positive, the penalty in
\eqref{eq:signed} then excludes every nonpositive product.
\end{proof}

\subsection{When two points suffice}
Call the real span of \(\Re(X+\ii Y)^n,\Im(X+\ii Y)^n\) the sectoral
plane about the \(W\)-axis.

\begin{theorem}\label{rigidity}
For \(n\ge1\), two members of \(\mathcal H_n\) have exactly two common
zeros if and only if, in suitable orthonormal coordinates, they form a
basis of the sectoral plane.
\end{theorem}

\begin{proof}
The two points are antipodal by homogeneity. At each point both
orders are at most \(n\) by Lemma~\ref{lem:leading}. Therefore
Proposition~\ref{minimum} forces both orders to equal \(n\).
Rotate one point to the north pole. A homogeneous form \(f\) of
degree \(n\) whose restriction \(f(x,y,1)\) has order \(n\) at zero is
independent of \(W\). The planar harmonic equation then places it in
the sectoral plane. The same holds for \(g\). The two are independent
since a single harmonic of positive degree has infinitely many zeros.
Conversely an invertible linear change of the two sectoral generators
leaves their zero set unchanged, and \((X+\ii Y)^n=0\) on the sphere
exactly at the two poles.
\end{proof}

\paragraph{Orders and tangencies.}
A branch of one function can be tangent to a branch of the other.
The product in Gichev's question counts pairs of branches.
For example \(XW+(X^2-Y^2)\) and \(XW-(X^2-Y^2)\) are harmonic
quadrics. Both vanish to order one at the north pole and have the
same tangent there. The common zero set is finite, since \(XW=0\)
and \(X^2=Y^2\). In the affine chart at the pole their local ideal is
\((x,y^2)\), of length two, whereas the branch product is one.
The proof of Theorem~\ref{main} never identifies these two multiplicities.

\paragraph{Perturbations.}
On sufficiently small disjoint discs about the finitely many zeros,
the boundary degrees persist under all sufficiently small perturbations.
A sufficiently small transverse perturbation therefore has at least
\(\sum_{p\in Z}|\deg_p(u,v)|\ge 2n\) zeros. Such perturbations exist
in the eigenspace by parametric transversality, since at each point
the evaluation of a pair of forms is onto \(\R^2\) (use a zonal
harmonic in each slot). There is no analogous equality between
the number of nearby simple points and the branch product.
Gichev describes that product as a maximum \cite[pp.~9--10 of the preprint]{G}.
For \(XW,\ XW+X^2-Y^2\), add \(\delta(2W^2-X^2-Y^2)\)
to the second form. Near the north pole both original orders are one.
In the chart \(W=1\) the new zeros have \(x=0\),
\(y^2=2\delta/(1+\delta)\). Either two or no nearby real points
occur according to the sign of a small nonzero \(\delta\).

\paragraph{The role of the sphere.}
A pair in the degree-\(n\) space on the round real projective plane
(\(n>0\) even) lifts to the sphere. Its gcd count is at least \(n\)
and a single common point is possible, precisely for a sectoral pair
up to a change of basis and rotation. In contrast, the two functions
\(\cos x,\sin x\) on a flat square torus lie in the same eigenspace
and have no common zero. The local calculation alone cannot force
a global lower bound.

\sect{When can the number of points drop?}\label{sec:minima}
We now vary the degrees and the dimension. On \(S^s\) take \(s\)
real restrictions of homogeneous harmonic polynomials of positive
degrees in \(s+1\) variables. A common zero is transverse if the
joint differential on its tangent space is invertible. An empty
intersection is transverse. We count points on the sphere itself,
so each antipodal pair counts twice.

\begin{theorem}\label{high}
In each row the two entries give the exact minima, and both are
attained. The last column counts distinct points and allows singular zeros.
\end{theorem}
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}llrr@{}}
\toprule
Sphere & Degrees & Transverse & Distinct\\
\midrule
\(S^2\)& \(n,n\)&\(2n\)&2\\
\(S^2\)& \(n\ne m\), both odd &2&2\\
\(S^2\)& \(n\ne m\), at least one even &0&0\\
\(S^s,\ s\ge3\)& \(s\) copies of odd \(n\)&2&2\\
\(S^s,\ s\ge3\)& \(s\) copies of even \(n\)&0&0\\
\bottomrule
\end{tabular}
\end{center}

For the question of Akhiezer and Kazarnovskii
\cite[Section~5, Remark~2]{AK} it matters whether one counts distinct
points or requires a transverse system. Even on the two-sphere
the two answers for equal degrees differ as soon as \(n>1\).
Gichev already gave an empty intersection for three quadrics on
\(S^3\) \cite[p.~4 of the preprint]{G04}. Below we realize the last two rows
by the same construction in every dimension.

\paragraph{Lower bounds.}
An odd map \(S^s\to\R^s\) vanishes by Borsuk--Ulam \cite{BU}, so a
system of odd degrees has an antipodal pair. In equal degree on
\(S^2\), Theorem~\ref{main} gives \(2n\) at transverse zeros.
Theorem~\ref{rigidity} and antipodal symmetry give the unrestricted
minimum, since the empty intersection contradicts Theorem~\ref{main}.

\subsection{A construction in four coordinates and its extension}
For degree one the first \(m\) coordinate functions on \(S^m\) have exactly
two common zeros. Their differentials are independent at both poles.
For \(n\ge2\) we use the following construction.

Write \(m=3+j\), \(j\ge0\), and use coordinates
\(z=x+\ii y,\ w=u+\ii v,\ Y_1,\ldots,Y_j\) on \(\R^{m+1}\).
Write \(n=2d+e\) with \(d\ge1\) and \(e\in\{0,1\}\). Put
\[
 B(s,v,x)=\Re(s+\ii x)^n+s\Re(v+\ii x)^{n-1},\qquad
 \eta=2^{-n-2}.
\]
Define \(m\) real components by
\begin{align}
 H_1+\ii H_2 &= z^n+\bar z^{\,e}w^{2d},\label{pair}\\
 H_3 &= \Im\!\left(z^{d+e}\bar w^{\,d}\right)+\eta B(u,v,x),\label{third}\\
 H_{3+i}&=B(Y_i,v,x),\qquad 1\le i\le j . \label{rest}
\end{align}
Each has degree \(n\). A power of a complex coordinate or its conjugate
is harmonic, as are products of harmonic polynomials in disjoint
variables. In particular the factor \(s\) in the second term of \(B\)
uses a variable separate from \(v,x\). This verifies harmonicity.

\begin{proof}[Proof of Theorem~\ref{high} for \(m\ge3,\ n\ge2\)]
Suppose first that \eqref{pair} vanishes with \(z\ne0\). Taking
moduli gives \(|z|=|w|=r>0\). Write \(A=z^{d+e}\bar w^{\,d}\).
Multiplication of \eqref{pair} by \(z^e\bar w^{\,2d}\) gives
\[
        A^2=-|z|^{2e}|w|^{4d}=-r^{2n}.
\]
Thus \(|\Im A|=r^n\). Since \(|B(u,v,x)|\le 2(2r)^n\),
the correction in \eqref{third} has size at most \(r^n/2\).
Consequently every common zero has \(z=0\).

For even \(n\), \eqref{pair} now forces \(w=0\) as well.
Equations \eqref{rest} become \(Y_i^n=0\), leaving only the origin.
For odd \(n\), the remaining equations reduce to
\[
          s(s^{2d}+v^{2d})=0,\qquad s=u,Y_1,\ldots,Y_j .
\]
They force \(u=Y_1=\cdots=Y_j=0\), and both points \(v=\pm1\)
indeed solve all the equations.

At either point use \(x,y,u,Y_1,\ldots,Y_j\) as tangent coordinates.
The differential of \eqref{pair} is
\((-1)^d(\dd x-\ii\dd y)\). The term \(A\) has zero differential
because \(d+e\ge2\), and the linear part of \(B(s,v,x)\) is \(s\).
The remaining rows are \(\eta\dd u,\dd Y_1,\ldots,\dd Y_j\).
This gives full rank.
\end{proof}

\subsection{Separating different degrees on the two-sphere}\label{unequal}
Write a point of \(S^2\) as \((x,y,t)\). Let \(P_j\) be any nonzero
real multiple of the degree-\(j\) Legendre polynomial and
\(\lambda_j=j(j+1)\). We use
\[
 (1-t^2)P_j''-2tP_j'+\lambda_j P_j=0.
\]
There are \(j\) simple roots in \((-1,1)\). For completeness, differentiate
\((1-t^2)^j\) successively. At each step before the last one, both
endpoints are still zeros, so Rolle's theorem gives at least one
additional interior zero. The final polynomial has degree \(j\).
The endpoints are nonzero by their original multiplicity. Parity and
simplicity show that the origin is a root exactly for odd \(j\).

\paragraph{The modes.}
For each \(k\ge0\), \(\Re(x+\ii y)^k\,P_j^{(k)}(t)\) is a spherical
harmonic of degree \(j\) or zero. Indeed \(U=P_j^{(k)}\) satisfies
\[
 (1-t^2)U''-2(k+1)tU'+(\lambda_j-k(k+1))U=0 .
\]
Substituting \((1-t^2)^{k/2}\cos(k\theta)U(t)\) in the spherical
Laplacian proves the claim. The modes with \(k>j\) vanish identically.
For equal degrees use \(P_n(t),xP_n'(t)\). The common zeros have
\(x=0\) and \(t\) a root of \(P_n\). Each level gives exactly two
points with \(y\ne0\). In the coordinates \((t,x)\) the Jacobian
determinant there equals \(P_n'(t)^2\).

\paragraph{Unequal degrees.}
Define
\[
 R=x^2-y^2,\qquad Q=2R^2-(1-t^2)^2=\Re(x+\ii y)^4 .
\]
For \(c\in\R\) put
\begin{equation}\label{def}
 F_{j,c}=P_j(t)+\eps RP_j''(t)+\tfrac18\eps^2 QP_j^{(4)}(t)
                         +c\eps^3 xP_j'(t).
\end{equation}
The pair is \(F_{n,1},F_{m,0}\), with \(n\ne m\).
We prove that for every sufficiently small nonzero \(\eps\) it has
exactly the zeros prescribed by Theorem~\ref{high}. The fourth mode
handles coincident nonzero levels and the first mode handles the equator.

\begin{lemma}\label{gap}
No sequence of common zeros with \(\eps\to0\), \(\eps\ne0\), can
converge to a point of nonzero height.
\end{lemma}
\begin{proof}
Suppose the limiting height is \(r\ne0\). Continuity gives
\(P_n(r)=P_m(r)=0\), so \(s=1-r^2>0\). Write \(R_0,Q_0\) for the limits
of \(R,Q\). Evaluating the differential equation and its first two
derivatives at \(r\) gives
\begin{align*}
 a &= P_j''(r)/P_j'(r)=2r/s,\\
 d_j &= P_j'''(r)/P_j'(r)=(4ra+2-\lambda_j)/s,\\
 b_j &= P_j^{(4)}(r)/P_j'(r)=(6rd_j+(6-\lambda_j)a)/s.
\end{align*}
The first coefficient is independent of \(j\), so separating the
levels to first order would fail.

Set \(u=(t-r)/\eps\). Divide the first zero equation by \(\eps\) and
use the polynomial quotient \(P_n(t)/(t-r)\), extended at \(r\) by
\(P_n'(r)\ne0\). It follows that \(u\to u_0=-R_0 a\). For both equations
Taylor expansion of \eqref{def}, now with \(u\) bounded, gives
\[
 0=\frac{F_{j,c}}{P_j'(r)}
 =\eps(u+Ra)+\eps^2\left(\tfrac12u^2a+Ru d_j+\tfrac18 Q b_j\right)
   +O(\eps^3).
\]
Here \(R,Q\) are the current values along the sequence. Subtraction
cancels the entire first-order term. Division by \(\eps^2\) would yield,
with \(\Delta=\lambda_n-\lambda_m\),
\begin{align*}
 0&=R_0u_0(d_n-d_m)+Q_0(b_n-b_m)/8\\
  &=\frac{r\Delta}{s^2}(2R_0^2-Q_0)=r\Delta\ne0 .
\end{align*}
This contradiction proves the lemma. The factor \(1/8\) in
\eqref{def} is what makes the gap independent of longitude.
\end{proof}

\paragraph{The equator.}
A limiting common zero of height zero requires both degrees to be
odd. In this case the even derivatives of \(P_j\), including order zero,
vanish at zero, so
\[
 F_{j,c}=t\,A_j(\eps,t,R)+c\eps^3xP_j'(t),\qquad
 A_j(0,0,R)=P_j'(0)\ne0
\]
for a polynomial \(A_j\). As \(|R|\le1\), the second equation forces
\(t=0\) near the equator for all sufficiently small \(\eps\). The first
then forces \(x=0\). Conversely, the two points \((0,\pm1,0)\) are
zeros. In coordinates \((x,t)\) the determinant there equals
\(\eps^3P_n'(0)A_m(\eps,0,-1)\ne0\). Compactness of the sphere together
with Lemma~\ref{gap} excludes any further zeros as \(\eps\to0\).
This completes the proof of Theorem~\ref{high}.

\paragraph{Relation to the common-root problem.}
Deng's preprint \cite{Deng} asserts that different Legendre polynomials
have no common nonzero root. Given that assertion one can use the
unperturbed zonal pair, adding just the first mode in the odd--odd
case. The proof above allows hypothetical common roots at nonzero
height and establishes no assertion about their existence. Its use of
the differential equation is independent of the arithmetic argument in
\cite{Deng}.

\paragraph{Example in degrees one and three.}
Take \(P_1=t\) and \(P_3=(5t^3-3t)/2\). The first equation gives
\(t=-\eps^3x\). The second is
\(t((5t^2-3)/2+15\eps R)=0\).
For \(0<|\eps|<1/20\) the bracket is strictly negative since
\(|R|\le1\) and \(|t|\le |\eps|^3\). Thus the only common zeros
are \((0,\pm1,0)\), and both are transverse.

\paragraph{Scope of the table.}
For unequal degrees on \(S^2\) or for the higher-dimensional rows,
the same minima hold for any additive weight at least one on isolated
zeros and equal to one on simple zeros, among finite intersections.
The table leaves mixed degrees in dimensions \(s\ge3\) outside its scope.

\paragraph{Finiteness over the complex numbers.}
The minima are unchanged if one also requires finitely many complex
zeros on \(\sum_{i=0}^s X_i^2=1\), as in \cite[Section~4]{AK}.
Let \(P_1,\ldots,P_s\) be real harmonic forms of positive degrees
\(d_1,\ldots,d_s\). Put \(D=1+\sum_i(d_i-1)\) and let \(V_r\) be the
space of complex forms of degree \(r\). Consider the map
\[
 V_{D-1}\oplus\bigoplus_i V_{D-d_i}\longrightarrow V_D,\qquad
 (A,(B_i))\longmapsto X_0A+\sum_i P_i B_i .
\]
It is onto for the harmonic tuple
\[
 Q_i=\tfrac12\big((X_i+\ii X_0)^{d_i}+(X_i-\ii X_0)^{d_i}\big).
\]
Indeed, every degree-\(D\) monomial is divisible by \(X_0\) or by some
\(X_i^{d_i}\), and \(Q_i\equiv X_i^{d_i}\pmod{X_0}\).
A maximal minor nonzero at \(Q\) therefore defines a nonempty Zariski
open set. Along \(P+tQ\) its leading coefficient is its value at \(Q\),
since the columns from \(X_0A\) are fixed and every other column
depends linearly on the tuple. Thus only finitely many parameters
are exceptional, and good real tuples are dense.

Suppose the map is onto. Every common projective zero \(z\) has
\(z_0\ne0\), since otherwise all degree-\(D\) forms vanish there.
Choose a linear right inverse. Applied to \(X_i F\), it gives a first
component \(T_i F\) for \(F\in V_{D-1}\). Thus
\[
 (T_i F)(z)=(z_i/z_0)F(z).
\]
Evaluation at \(z\) is a nonzero eigenvector of the dual operator.
Each ratio has finitely many possible values, giving finitely many
projective zeros, each with at most two lifts to the quadric.

Start with a transverse minimizer \(P\). For small real \(t\),
compactness and the implicit function theorem preserve the real
count and transversality, including the empty case. Independence
can be imposed simultaneously. Since \(Q_i(e_j)=\delta_{ij}\) for
\(1\le i,j\le s\), the determinant of the perturbed evaluation
matrix is monic in \(t\). For the distinct minimum in equal degrees on
\(S^2\), the sectoral pair already forces both \((X+\ii Y)^n\) and
\((X-\ii Y)^n\) to vanish, leaving just the two poles over \(\C\).

\subsection{Realizing all pairwise minima at once}
The separation of nonzero heights in Lemma~\ref{gap} is uniform
in the longitude. This allows many pairs to be treated together.

\begin{theorem}\label{min}
Given any finite list of positive degrees, including repetitions, one
can choose harmonics with smooth nodal sets, no triple points and
pairwise transverse intersection counts
\[
 N(i,j)=
 \begin{cases}
  2j & i=j,\\
  2 & i\ne j,\quad i,j\ \text{both odd},\\
  0 & i\ne j,\quad \text{otherwise}.
 \end{cases}
\]
Within each degree \(j\) one may insist on linear independence if its
multiplicity is at most \(2j+1\). In particular one may take a basis
of each eigenspace in any finite collection, without requiring
orthogonality.
\end{theorem}

\begin{proof}
Give the entries of the list distinct real labels \(c\) and use
\(F_{j,c}\) from \eqref{def}. For small \(\eps\) all nodal sets
are smooth. At \(\eps=0\) the tangent vector
\((-xt,-yt,x^2+y^2)\) differentiates \(P_j(t)\) to
\((1-t^2)P'_j(t)\), which is nonzero at every root. Compactness
preserves this property for small perturbations.

For two copies of degree \(j\) with labels \(c\ne d\), subtract
the equations and divide by \((d-c)\eps^3\). For \(\eps\ne0\)
the resulting system is
\[
                 F_{j,c}=0,\qquad xP'_j(t)=0.
\]
At \(\eps=0\) it has precisely the \(2j\) transverse zeros found
above. Each persists uniquely by the implicit function theorem,
and compactness excludes further zeros. The row operations
preserve transversality for every nonzero \(\eps\).

For unequal degrees Lemma~\ref{gap} still applies since neither
label enters the expansion through order two. A limiting common
zero therefore requires two odd degrees and height zero. The
equations near the equator are linear in \(t,\eps^3x\) with rows
\((A_n,cP'_n)\) and \((A_m,dP'_m)\). Their determinant at
\(\eps=t=0\) is \((d-c)P'_n(0)P'_m(0)\ne0\), uniformly in \(R\).
Hence only \((0,\pm1,0)\) remain. There the Jacobian in \((t,x)\)
is the same matrix determinant times \(\eps^3\), so both zeros
are transverse. Finiteness of the list allows a single choice of
small nonzero \(\eps\) for all these conclusions.

Finally adjust the entries one by one. For the next entry of
degree \(j\), choose a direction in \(\HH_j\) nonzero at all
intersection points of the preceding entries. Each excluded
hyperplane is proper, as the zonal harmonic about that point
does not vanish there. If the multiplicity is at most \(2j+1\),
also exclude the span of earlier entries of this degree. A finite
union of proper subspaces cannot fill \(\HH_j\). Along the chosen
line each excluded subspace costs at most one parameter value.
A sufficiently small change preserves smoothness and all pair
counts by the same implicit function and compactness argument.
This removes triple points and gives the asserted independence.
\end{proof}

\sect{When common zeros form a curve}\label{sec:curves}
Finiteness entered Lemma~\ref{chart} at just one point. It ruled
out a common factor. What can such a factor look like if we allow
infinitely many zeros? Gichev described examples made of circles,
possibly with extra points \cite[p.~3 of the preprint]{G04},
\cite[after Proposition~4]{G}, \cite[Section~4]{G21}.
Here a circle means a nondegenerate plane section of the sphere,
including a small circle.

\begin{theorem}\label{circles}
For \(1\le n\le4\), the common zeros of two linearly independent
members of \(\HH_n\) are a finite union of circles and points.
For every \(n\ge5\) there is such a pair whose common zeros cannot
be covered by any finite family of affine planes.
\end{theorem}

\subsection{The obstruction in small degrees}
Take a greatest common homogeneous divisor \(w\) of the two forms,
of degree \(r<n\). The quotients are coprime over \(\C\) by
conjugation, so only finitely many projective points can remain
outside \(w=0\) by B\'ezout. For \(r=0,1\) this suffices.
The case \(r=n-1\) is contained in \cite[Theorem~4.1]{G21}. Here is a
short argument. Rotate and take linear combinations to obtain the
harmonic forms \(xw,yw\). Then \(x\Delta w+2w_x=y\Delta w+2w_y=0\),
so \(xw_y-yw_x=0\). Restriction to the sphere gives a nonzero
polynomial in \(z\) by rotational symmetry. Its zeros are parallels
and possibly poles.

It remains to consider \(n=4,\ r=2\). Diagonalize
\(w=ax^2+by^2+cz^2\). Repeated eigenvalues give rotational symmetry.
A zero eigenvalue gives only planes or an axis as the real zero set.
Suppose \(a,b,c\) are nonzero and distinct. On quadrics the map
\(T(h)=\Delta(wh)/2\) acts on \(xy,xz,yz\) by the respective scalars
\(3a+3b+c,\ 3a+b+3c,\ a+3b+3c\). At most one vanishes.
The remaining block on \(x^2,y^2,z^2\) is
\[
 M=\begin{pmatrix}6a+b+c&a&a\\ b&a+6b+c&b\\ c&c&a+b+6c\end{pmatrix}.
\]
The minors \(b(5a+b+c)\) and \(-a(a+5b+c)\) cannot both vanish.
If the first scalar vanishes, \(c=-3(a+b)\) gives
\(\det M=96(a-b)^2(a+b)\ne0\). Permuting the axes covers either
other scalar. Thus \(\dim\ker T\le1\), which precludes two
independent multiples.

\begin{lemma}\label{nocover}
The spherical section of a real indefinite ternary quadratic form
with three distinct nonzero eigenvalues cannot be covered by
finitely many affine planes.
\end{lemma}
\begin{proof}
Its real projective conic is smooth and has infinitely many points.
A plane through the origin gives a projective line, meeting the
conic in at most two points. For a plane \(L(x)=d\), \(d\ne0\),
the directions lie on \(L(x)^2-d^2\|x\|^2=0\). This quadratic
has a repeated eigenvalue and so cannot be proportional to the
given form. The latter is irreducible even over \(\C\), by rank
three. B\'ezout gives at most four common projective points.
Each direction lifts to at most two points on the sphere.
\end{proof}

\subsection{Two cones in degree five}
We first find which noncircular quadratic factors can actually
occur in degree five. This will give a concrete counterexample
before we turn to arbitrary degrees.

\begin{prop}\label{twocones}
Up to orthogonal transformations and nonzero scaling, exactly two
indefinite quadratic forms with distinct nonzero eigenvalues divide
two independent harmonic quintics. They are \(w=ax^2+by^2+z^2\),
where
\begin{equation}\label{ab}
 s=1\pm2\sqrt2,\qquad
 a,b=\frac{s\pm\sqrt{s^2+28s+52}}{2}\quad(a>b).
\end{equation}
For each of them the space of harmonic quintic multiples has
dimension two.
\end{prop}
\begin{proof}
With \(w=ax^2+by^2+cz^2\), the block of \(T\) on
\(x^3,xy^2,xz^2\) is
\[
 U_x=\begin{pmatrix}10a+b+c&a&a\\3b&3a+6b+c&b\\3c&c&3a+b+6c\end{pmatrix}.
\]
The minors \(-a(3a+5b+c)\) and \(a(3a+b+5c)\) exclude rank below
two. The \(y,z\) blocks are obtained by permutation. The remaining
monomial \(xyz\) has eigenvalue \(3(a+b+c)\). If that vanishes,
\(\det U_x=-48a(a+2b)^2\ne0\) and likewise for the other blocks.
Consequently two of the large blocks must be singular. Relabel
them \(x,y\) and normalize \(c=1\).

Write \(F(a,b)=\det U_x/6\) in this normalization, so the other
condition is \(F(b,a)=0\). With \(s=a+b,\ p=ab\), expansion gives
\begin{align*}
 P&=F(a,b)+F(b,a)=16s^3+42s^2+20s+40p+2,\\
 Q&=(F(a,b)-F(b,a))/(a-b)=14s^2+28s+8p+6,\\
 P-5Q&=4(4s+1)(s^2-2s-7).
\end{align*}
If \(s=-1/4\), \(Q=0\) would give \(a=b\).
Otherwise \(s^2=2s+7\) and \(p=-7s-13\), giving exactly
\eqref{ab}. In both cases \(b<0\), and \(8<a<9\) for the plus
choice while \(1/10<a<11/100\) for the minus choice. The ratios
of the larger to the smaller positive eigenvalue therefore lie in
disjoint intervals. A negative scaling would reverse the inertia.
Both triples give singular \(x,y\) blocks. If all three blocks were singular,
normalization by \(b\) would make both
other coefficients negative, whereas every solution above has
\(ab<0\). Thus the nullity is exactly two.
\end{proof}

\paragraph{An explicit pair.}
Choose \(s=1+2\sqrt2\), so \(a,b=(1+2\sqrt2\pm\sqrt{89+60\sqrt2})/2\).
Set
\[
 A=a(3a+b+5),\quad C=7a+b+1,\quad B=-3A-(3a+b+6)C,
\]
and let \(R(a,b;x,y,z)=Ax^2+By^2+Cz^2\). Choose the two quintics
\begin{equation}\label{quintic}
             u=xwR(a,b;x,y,z),\qquad v=ywR(b,a;y,x,z).
\end{equation}
Directly, \(\Delta u=-12xy^2F(a,b)\) and
\(\Delta v=-12x^2yF(b,a)\), both zero by the calculation above.
The two forms are nonzero with different \(x\)-parities. On the
sphere \(w=0\) is the union of two smooth ovals,
\[
 (a-b)x^2+(1-b)z^2=-b,\qquad y=\pm\sqrt{1-x^2-z^2}.
\]
Both semiaxes are less than one. Lemma~\ref{nocover} gives the
second assertion of Theorem~\ref{circles} in degree five.

\begin{figure}[htbp]
\centering
\begin{minipage}{0.39\linewidth}
\centering
\begin{tikzpicture}[x=2.21cm,y=2.21cm]
  \draw[ink!50,thin] (0,0) circle[radius=1];
  \draw[ink!35,->] (-1.09,0)--(1.13,0) node[right,text=ink] {\(x\)};
  \draw[ink!35,->] (0,-1.09)--(0,1.13) node[above,text=ink] {\(z\)};
  \draw[link,line width=1.15pt] (0,0) ellipse[x radius=.595670,y radius=.907687];
  \foreach \a in {-1,1}{
    \fill[warm] (0,\a) circle[radius=1.9pt];
    \draw[warm,fill=white,line width=1pt] (0,.310078*\a) circle[radius=2.05pt];
    \foreach \b in {-1,1}{
      \draw[warm,fill=white,line width=1pt] (.887450*\b,.359040*\a) circle[radius=2.05pt];
    }
  }
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{0.59\linewidth}
\centering\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccr@{}}
\toprule
Equations & \(x^2,y^2,z^2\) & \(w\) & Points\\
\midrule
\(x=y=0\) & \(0,0,+\) & \(+\) & 2\\
\(x=R_2=0\) & \(0,+,+\) & \(-\) & 4\\
\(R_1=y=0\) & \(-,0,+\) & \(-\) & 0\\
\(R_1=R_2=0\) & \(+,+,+\) & \(+\) & 8\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Projection of \eqref{quintic} along the \(y\)-axis.
The two ovals project to the same ellipse. Filled points lift once,
open points twice. The table counts only the isolated zeros.}
\label{fig:conic}
\end{figure}

There are also exactly fourteen isolated points. Let \(R_1,R_2\)
denote the two residual quadrics in \eqref{quintic}. Each row of
Figure~\ref{fig:conic} gives two linear equations in the squared
coordinates. For row vectors \(r_1,r_2\) of their coefficients the
solution on the sphere is \(N/(N_1+N_2+N_3)\), where
\(N=r_1\times r_2\). The signs follow by substitution, for instance
by bounding \(a,b\) within \(10^{-8}\) of \(8.50687641,-4.67844929\)
respectively in these products. The bounds follow by squaring in
\eqref{ab}. No denominator or value of \(w\) vanishes. The script
\code{polynomial\_check.py} verifies all four rows by rational interval arithmetic.

\subsection{Forcing a common quadratic factor in every degree}
It would not suffice to find two harmonic multiples of different
degrees. Agranovsky and Krasnov \cite{AKr} relate quadratic
divisors to Niven's equations (see the version of their Theorem~1.2
in \cite[Theorem~A]{Greil}). For example, a diagonal harmonic
quadratic \(w\) and \(xyz\,w\) have degrees two and five.
To make the degrees agree we let the cone move until two Niven
parameters meet. We use Greilhuber's construction
\cite[Section~3]{Greil} and endpoint analysis
\cite[Section~4, Lemmas~1 and~2]{Greil}, deriving
the two needed limits in a normalization with fixed outer endpoints.

\begin{proof}[Completion of the proof of Theorem~\ref{circles}]
Take \(a_1=0,\ a_2=t,\ a_3=1\), where \(0<t<1\). Choose parities
\(\epsilon_j\in\{0,1\}\) and put \(m_1\) ordered roots \(\xi_i\)
in \((0,t)\), then \(m_2\) more in \((t,1)\). Maximize
\[
 \Phi=\sum_{i,j}(1+2\epsilon_j)\log|\xi_i-a_j|
                   +4\sum_{i<r}\log|\xi_i-\xi_r|.
\]
The boundary values tend to \(-\infty\). The first sum has negative
definite diagonal Hessian, and the second sum adds nonpositive
quadratic forms. There is a unique interior maximum, depending
smoothly on \(t\) by the implicit function theorem. Write
\[
 K(\xi)=\sum_{j=1}^3\frac{x_j^2}{\xi-a_j},\qquad
 H=x^\epsilon\prod_i K(\xi_i).
\]
Since \(\nabla K(\xi_i)\cdot\nabla K(\xi_r)
=4(K(\xi_i)-K(\xi_r))/(\xi_r-\xi_i)\), the product rule gives
\[
 \Delta H=2x^\epsilon\sum_i
 \left(\sum_j\frac{1+2\epsilon_j}{\xi_i-a_j}
                      +4\sum_{r\ne i}\frac{1}{\xi_i-\xi_r}\right)
                 \prod_{r\ne i}K(\xi_r)=0 .
\]
The coefficients in parentheses are the derivatives of \(\Phi\).

Put \(e=n\bmod 2\) and \(e'=1-e\). Use the two choices
\[
\begin{array}{c|c|cc}
     &\epsilon&m_1&m_2\\\hline
 f &(0,0,e)&1&(n-2-e)/2\\
 g &(1,0,e')&2&(n-5-e')/2 .
\end{array}
\]
They give degree \(n\), are admissible for every \(n\ge5\), and
have different parity in \(x_1\). Compare the first roots after
writing the left group as \(tX_i\) and the right group as
\(t+(1-t)Y_i\).

In the logarithms of distances within each group, including those
to its two endpoints, remove the constant terms \(\log t\) or
\(\log(1-t)\) with their weights. All remaining logarithms are
nonpositive. At a fixed interior choice of distinct normalized
roots their sum is bounded below uniformly in \(t\), since even the
cross-group distances stay bounded away from zero there. Therefore
at the maxima the normalized coordinates stay away from both
endpoints and from each other within their respective groups.

Multiply the critical equations in the left group by \(t\) and
pass to either limit. The resulting equations are
\[
 \frac{A}{X_i}+\frac{B}{X_i-1}
         +4\sum_{\substack{r\ne i\\r\le m_1}}\frac1{X_i-X_r}=0,
 \qquad A=1+2\epsilon_1,\qquad
 B=\begin{cases}
 1+2\epsilon_2 & (t\downarrow0),\\
 2+2\epsilon_2+2\epsilon_3+4m_2 & (t\uparrow1).
 \end{cases}
\]
In the second limit all right roots merge with the endpoint \(1\).
Strict concavity again gives uniqueness, so the limits hold without
subsequences. Write \(U=A+B\). The single root for \(f\) is \(A/U\).
For \(g\) we have \(A=3\). If \(P\) is monic with the two limiting
roots then \(2X(1-X)P''+[A-UX]P'\) vanishes at those roots.
Comparing coefficients gives
\[
             (U+2)(U+4)X^2-10(U+2)X+15=0 .
\]
At \(t\downarrow0\) the first roots for \(f,g\) tend respectively
to \(1/2\) and \((5-\sqrt5)/8<1/2\). At \(t\uparrow1\) they tend
to \(1/(2n-1)\) and the smaller zero of
\[
        (2n-3)(2n-1)X^2-10(2n-3)X+15 .
\]
At \(1/(2n-1)\) this polynomial equals \(12(n+1)/(2n-1)>0\)
and is still decreasing. The order has reversed. Hence for some
interior \(t\) the first roots agree. Their common \(K(\xi_1)\)
has three distinct nonzero coefficients of mixed signs.
Lemma~\ref{nocover} finishes the proof.
\end{proof}

Thus the same factorization that prevents a nontrivial common
divisor in a finite intersection also locates the first degree
in which the common curve can depart from circles.

\clearpage
\sect{Formal verification and scope}\label{sec:lean}
The \href{https://github.com/arturfse/math/tree/63dbe326dbe9bdeb1eea8feaa72ba1300f51160f/02-gichev}{project sources and verification logs} use Lean and Mathlib v4.37.1.
The formalization starts with real homogeneous polynomials and the vanishing of the
ordinary Laplacian. The count on \(\sph\) uses intrinsic tangent lines.
For a point \(p\) and a form \(f\), the counted set consists of real
one-dimensional subspaces spanned by the nonzero velocities at zero
of smooth local curves on \(\sph\) through \(p\) along which \(f\)
vanishes. No generic-position assumption enters this definition.
The statement \code{gichev\_complete} takes any pair of positive
equal degree, including a zero form. It concludes either that the
common set is infinite or that it is finite, both branch counts at
each of its points lie in \([1,n]\), and both the gcd and the product
bounds hold. Its quantifiers therefore cover singular intersections
and the infinite case in one declaration.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.383\linewidth}c>{\raggedright\arraybackslash}p{.525\linewidth}@{}}
\toprule
Claim & Since & Lean declarations\\
\midrule
Theorem~\ref{wind} and local sharpness & \textsf{\scriptsize v1} & \code{winding\_gcd}, \code{sharp\_orders}\\
Fixed harmonic initial forms & \textsf{\scriptsize v1} & \code{shared\_spectrum}, \code{separate\_restriction}, \code{separate\_unique}\\
Harmonic germs with fixed orders & \textsf{\scriptsize v1} & \code{all\_planar\_indices}\\
Theorem~\ref{main}, both routes & \textsf{\scriptsize v1} & \code{sphere\_gcd}, \code{sphere\_gcd\_signature}\\
Sharpness and Corollary~\ref{distinct} & \textsf{\scriptsize v1} & \code{sphere\_gcd\_sharp}, \code{sphere\_coprime\_count}\\
Gichev's bound with all cases & \textsf{\scriptsize v1} & \code{gichev\_complete}\\
Tangent lines and orders & \textsf{\scriptsize v2} & \code{line\_count}, \code{branches\_order}\\
Minimum weight and signed count & \textsf{\scriptsize v2} & \code{sphere\_minimum}, \code{signed\_bound}\\
Central signature & \textsf{\scriptsize v2} & \code{ELK.elk\_formula}, \code{ELK.moment\_signature}\\
Two points, Theorem~\ref{rigidity} & \textsf{\scriptsize v2} & \code{two\_zeros\_iff}, \code{sphere\_two\_distinct}\\
Minima, Theorem~\ref{high} & \textsf{\scriptsize v2} & \code{sphere\_table}, \code{sphere\_min}, \code{odd\_zero}\\
Quintic counterexample & \textsf{\scriptsize v1} & \code{Conic.not\_circles}\\
Crossings and polynomial germs & \textsf{\scriptsize v2} & \code{crossing}, \code{all\_intermediate}\\
Equality, Corollary~\ref{equality} & \textsf{\scriptsize v2} & \code{equality\_signs}\\
Theorem~\ref{circles} and the isolated points & \textsf{\scriptsize v2} & \code{circles\_iff}, \code{quintic\_isolated}\\
Two cones, Proposition~\ref{twocones} & \textsf{\scriptsize v2} & \code{Five.necessary}, \code{basis}, \code{distinct}\\
Separated rays and Corollary~\ref{modeclass} & \textsf{\scriptsize v2} & \code{separated\_sign}, \code{mode\_spectrum}\\
Elliptic equations and eigenfunctions & \textsf{\scriptsize v2} & \code{elliptic\_jet\_index}, \code{eigen\_index}\\
Surface germs, Theorem~\ref{spec} & \textsf{\scriptsize v2} & \code{surface\_shared}, \code{surface\_separated}, \code{surface\_polynomials}\\
Even degree on the projective plane & \textsf{\scriptsize v2} & \code{projective\_gcd}, \code{one\_iff}\\
Examples in Section~\ref{sec:germs} & \textsf{\scriptsize v2} & \code{gcd\_six\_example}, \code{two\_indices}\\
Simultaneous minima, Theorem~\ref{min} & \textsf{\scriptsize v2} & \code{Joint.full\_list}\\
Complex finiteness & \textsf{\scriptsize v2} & \code{sphere\_table\_complex}, \code{sphere\_min\_complex}\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The local \href{https://github.com/arturfse/math/blob/63dbe326dbe9bdeb1eea8feaa72ba1300f51160f/02-gichev/formal/verification/comparator-full/FullChallenge.json}{Comparator run} covered all 45 declarations
in the table. The middle column records when each was first checked.
Version 1 covered 12 declarations. Version 2 extends the check to the
remaining 33. The \href{https://github.com/arturfse/math/blob/63dbe326dbe9bdeb1eea8feaa72ba1300f51160f/02-gichev/STATEMENTS.md}{reference statements} were transcribed
from the Lean sources. All six checkers accepted the proof export.
Comparator rejected four deliberately altered specifications.
The audit covers 304 proof modules and allows only propositional
extensionality, classical choice and quotient soundness.
The paper alone gives the general perturbation argument after
Theorem~\ref{rigidity}, the local-algebra steps of Proposition~\ref{minimum},
and the additive-weight remark after Theorem~\ref{high}.
Existence of isothermal coordinates is a classical input.
Readers must still compare the formal statements with the original questions.

\paragraph{The global estimate.}
The signature proof uses \eqref{sigformula} in the plane-section case,
with the direct argument of Section~\ref{sec:global} formalized in
Lean. The general smooth local theorem in \cite{EL} is not an axiom
or a target of the project. The code only requires the chosen real
line at infinity to avoid the real intersection. It uses a second
linear form \(h\), regular modulo \((f,g)\), for multiplication of
degree-\(m\) representatives. It solves \(h^m R=PQ\) modulo \((f,g)\).
On a simple fibre this divides real squares by the positive factor
\(h(q)^{2n-2}\), leaving their signs unchanged. The second proof uses
test squares directly. The proofs share the construction of simple
fibres, the degree calculation in each disc and the angular bound.
A dependency check compares the two target types and follows each
proof term to check that neither uses the other route's signed bound.

The theorem \code{sharp\_finite} checks the actual pair
\eqref{modes} on the whole sphere. For Proposition~\ref{minimum},
\code{sphere\_minimum} uses a local order estimate. The key
linear algebra bound of the alternative proof is checked separately
in \code{Jordan.inertia}, using the sum of
\(\ker T^j\cap\operatorname{im} T^j\) over all \(j\).
\code{Projective.projective\_gcd} and \code{one\_iff} treat
the two-to-one quotient in even degree.

\paragraph{Minima.}
\code{Extremal.sphere\_min} treats every \(S^{3+j}\), \(j\ge0\),
including degree one. Its lower bound uses \code{OddZero.odd\_zero},
proved with mod-two cochains on subdivisions of a cross-polytope.
On \(S^2\), \code{SplitRoots.sphere\_table} gives a transverse
minimizer and a universal lower bound for finite transverse pairs.
For unequal degrees \code{SplitRoots.unequal\_minima} uses divided differences and
compactness in \((t,R,x)\). The complex refinement uses the
surjection onto \(V_D\) from Section~\ref{sec:minima}, with a
determinant of chosen lifts in place of a maximal minor.

\paragraph{Local scope.} A \href{https://github.com/arturfse/math/blob/63dbe326dbe9bdeb1eea8feaa72ba1300f51160f/02-gichev/notes/gcd-index.pdf}{three-page note} explains the local gcd bound and its sharpness.
The Lean proofs start with Mathlib's \code{HarmonicAt} on the complex
plane. The hypothesis on the initial form is a radial limit in every
direction. The proofs construct a holomorphic lift, remove the first
unit by analytic inversion, and transport the degree by a homotopy.
Theorems \code{Spectrum.shared\_spectrum} and
\code{Spectrum.separate\_unique} classify the range for fixed
leading forms. Theorem \code{Spectrum.all\_planar\_indices} allows
the leading forms to vary with the two orders fixed. For \eqref{cross} the code computes the increment of an
argument lift on each closed half wave. For polynomial remainders it
prescribes signs on opposite rays by squared products of linear forms.
For separated rays it computes the sign by reducing the frequencies.
In Corollary~\ref{modeclass} it checks the index on geodesic circles
and proves finiteness on the whole sphere.

\paragraph{Surfaces.}
The code uses a local parametrization with metric coefficients
and expands the Laplace--Beltrami operator in divergence form.
It freezes the principal matrices at the zero and checks the
gcd bound for proportional positive symbols. For the index list
it takes an oriented isothermal chart as given, verifies the
coordinate change, and realizes each allowed index by polynomial
germs there. No global realization on a prescribed surface is asserted.

\paragraph{Curves.}
For low degrees the formal proof uses interpolation to bound the
residual real set. For all \(n\ge5\), \code{Niven.all\_degrees}
constructs a pair defeating every finite family of proper planes.
In degree five the code classifies the possible diagonal ratios,
exhibits bases of the two spaces of multiples and distinguishes the
forms using \(\Delta w\) and \(\Delta^2(w^2)\). It also counts the
topologically isolated points of the displayed example.

\paragraph{Methodology and contact.}
AI assistants developed most of the mathematical arguments and
wrote the manuscript, verification programs and Lean proofs.
The project coordinator selected the problem and has not
independently checked the proofs or code. The work has not
undergone independent human peer review.
Please report corrections on \href{https://github.com/arturfse/math/issues}{GitHub}.

\smallskip
\noindent\emph{Project coordination and correspondence}\enspace
Artur Arslanov

\end{document}